\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{decorations.pathreplacing}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Poi}{\operatorname{Poi}}
\newcommand{\artanh}{\operatorname{artanh}}
\newcommand{\one}{\mathbf{1}}

\title{The regular tetrahedron is the optimal four-point quantiser\\ of the standard Gaussian in $\R^3$}
\author{Vamshi Jandhyala}
\date{12 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $G$ be a standard Gaussian vector in $\R^3$. We prove that among all sets of four points
$c_1,\dots,c_4\in\R^3$, the expected squared distance $\E\min_i|G-c_i|^2$ is smallest exactly when the
points are the vertices of a regular tetrahedron centred at the origin with circumradius
$w=2\sqrt3\arccos(-1/3)/\pi^{3/2}$, and that the minimum is $3-w^2$. This is the case $p=3$ of
Tarpey's conjecture that the regular simplex is the optimal $(p+1)$-point quantiser of $N(0,I_p)$.
The problem reduces to an inequality for the expected support function of four unit vectors under a
shifted Gaussian: $\E\max_i\langle G+y,u_i\rangle\le\sqrt{|y|^2+w^2}$, with equality only at $y=0$
and the regular tetrahedron. At $y=0$ this is the strict simplex mean width inequality of Mulgund.
For $0<|y|\le 9/20$ we prove a uniform bound with an explicit quadratic margin, by integrating the
uncovered part of the sphere over cap height after a height-dependent Lorentz boost, so that the
four-cap theorem on the sphere (Fejes T\'oth; in general dimension Jin, Li, Tan and Wang) applies at
every height. For $|y|\ge 9/20$ the
inequality follows from soft-covering bounds evaluated at finitely many field strengths in interval
arithmetic, and for $|y|\ge 11/2$ from one rational evaluation. Coplanar codebooks are handled by a
planar constant $L<852/625$. The arguments and computations were produced with AI systems; the
declaration in Section~\ref{sec:ai} states which.
\end{abstract}

\section{Introduction}

An $n$-point quantiser of a random vector $X$ in $\R^p$ is a set $C=\{c_1,\dots,c_n\}$ and its
distortion is $D(C)=\E\min_i|X-c_i|^2$. Optimal quantisers of the standard Gaussian are known in one
dimension and for two points in every dimension; Gou and Long recently settled three points in
every dimension \cite{GL}, which is the planar case of the following conjecture of Tarpey
\cite[Section~5.1]{Tarpey98}.

\medskip\noindent\textbf{Conjecture (Tarpey).} For every $p\ge1$, the optimal $(p+1)$-point quantiser
of $N(0,I_p)$ is a regular simplex centred at the origin.

\medskip
We prove the case $p=3$. Throughout, $G\sim N(0,I_3)$, $\alpha=\arccos(-1/3)$ and
\[
 w=\frac{2\sqrt3\,\alpha}{\pi^{3/2}}=1.18862\ldots,\qquad w^2=\frac{12\alpha^2}{\pi^3}=1.412818\ldots .
\]

\begin{theorem}\label{thm:main}
For every $c_1,\dots,c_4\in\R^3$,
\[
 \E\min_{1\le i\le4}|G-c_i|^2\ \ge\ 3-w^2=1.58718\ldots,
\]
with equality if and only if $c_1,\dots,c_4$ are the vertices of a regular tetrahedron with centre
$0$ and circumradius $w$.
\end{theorem}

\paragraph{The reduction.} Four affinely independent points lie on a unique sphere, so
$c_i=o+Ru_i$ with $|u_i|=1$. Expanding the square shows that the problem is equivalent to an
inequality about the \emph{shifted support function}
\[
 W(y;U)=\E\, h_U(G+y),\qquad h_U(v)=\max_{1\le i\le4}\langle v,u_i\rangle ,
\]
of four unit vectors $U=(u_1,\dots,u_4)$, namely
\begin{equation}\label{eq:field}
 W(y;U)\le\sqrt{|y|^2+w^2}\qquad\text{for all }U\text{ and all }y\in\R^3,
\end{equation}
with equality only when $y=0$ and $U$ is a regular tetrahedron (Section~\ref{sec:reduction}).
At $y=0$, \eqref{eq:field} says that the regular tetrahedron has the largest Gaussian mean width
among tetrahedra inscribed in the unit sphere. This simplex mean width inequality was proved for
$p=3$, with its equality case, by Sun, Hu and Lan \cite{SHL} (see also Goldsmith \cite{Goldsmith3}), and
in all dimensions by Mulgund \cite{Mulgund1,Mulgund2} (see also \cite{SYXI,JLTW}). None of these treats a
shifted Gaussian, and \eqref{eq:field} constrains every shift $y\ne0$, so the centred theorem alone does
not give it.

\paragraph{Strategy.} By rotation invariance, \eqref{eq:field} depends only on $m=|y|$ and on the
position of $U$ relative to the direction $e=y/m$. We split the field strength $m$ into four ranges,
shown in Figure~\ref{fig:ranges}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.9cm,y=1cm]
 \draw[->,thick] (0,0) -- (7.2,0) node[right] {$m=|y|$};
 \foreach \x/\l in {0/$0$,1.2/$\tfrac{9}{20}$,2.4/$\tfrac{7}{10}$,5.6/$\tfrac{11}{2}$}
   {\draw (\x,0.12) -- (\x,-0.12) node[below] {\l};}
 \fill (0,0) circle (2pt);
 \draw[decorate,decoration={brace,amplitude=5pt}] (0.05,0.3) -- (1.15,0.3)
   node[midway,above=6pt,align=center] {\small weak field\\ \small Sec.~\ref{sec:weak}};
 \draw[decorate,decoration={brace,amplitude=5pt}] (1.25,0.3) -- (5.55,0.3)
   node[midway,above=6pt,align=center] {\small intermediate field: soft covers at 15 nodes\\ \small Sec.~\ref{sec:band}};
 \draw[decorate,decoration={brace,amplitude=5pt}] (5.65,0.3) -- (7.1,0.3)
   node[midway,above=6pt,align=center] {\small large field\\ \small Sec.~\ref{sec:large}};
 \node[below=18pt,align=center] at (0,0) {\small mean width\\ \small \cite{Mulgund2}};
\end{tikzpicture}
\caption{The four ranges of the field strength and the method used on each.}
\label{fig:ranges}
\end{figure}

\begin{itemize}
\item $m=0$: the strict mean width inequality (Corollary~\ref{cor:zero}).
\item $0<m\le 9/20$: Theorem~\ref{thm:weak}, a uniform bound
 $W\le\sqrt{w^2+m^2}-m^2/500$. This is the heart of the paper. We write the uncovered part of the
 sphere as an integral over cap heights, apply at each height a Lorentz boost of the sphere whose
 rapidity depends on the height, and then use the four-cap theorem on the sphere, classical by
 Fejes T\'oth \cite{FT48,FT50} and proved in all dimensions by Jin, Li, Tan and Wang \cite{JLTW},
 at every height. The height dependence is chosen so that its Jacobian cancels the
 first-order effect of the field pointwise; only a second-order term remains, and it is bounded by an
 exact polynomial certificate.
\item $9/20\le m\le 11/2$: a soft-covering inequality bounds $W(me;U)$, uniformly in $U$, by finitely
 many explicit one-dimensional quantities, which are enclosed in interval arithmetic at 15 field
 strengths; convexity of $m\mapsto W(me;U)$ fills the gaps between them (Section~\ref{sec:band}).
\item $m\ge 11/2$: slicing along $e$ reduces to a planar four-point constant $L$, which we bound by
 $852/625$ with a 23-row table of rational evaluations, and a monotonicity argument reduces all large $m$
 to one rational evaluation (Section~\ref{sec:large}).
\end{itemize}
The planar constant also disposes of coplanar codebooks at once (Proposition~\ref{prop:coplanar}).

\section{Reduction to a shifted support function inequality}\label{sec:reduction}

For a codebook $C=\{c_1,\dots,c_4\}$ put
\[
 V(C)=\E\max_i\bigl(2\langle G,c_i\rangle-|c_i|^2\bigr),\qquad\text{so that}\qquad
 \E\min_i|G-c_i|^2=\E|G|^2-V(C)=3-V(C).
\]
Theorem~\ref{thm:main} is therefore the statement $V(C)\le w^2$ with equality exactly at the
centred regular tetrahedron of circumradius $w$.

\begin{definition}
The \emph{planar four-point constant} is
\[
 L=\sup\Bigl\{\E\max_{i\le4}\bigl(2\langle X,v_i\rangle-|v_i|^2\bigr):v_1,\dots,v_4\in\R^2\Bigr\},\qquad X\sim N(0,I_2).
\]
\end{definition}

\begin{proposition}\label{prop:coplanar}
If $c_1,\dots,c_4$ lie in an affine plane, then $V(C)\le L$. Since $L<852/625<w^2$
(Theorem~\ref{thm:L} and \eqref{eq:wlow}), no coplanar codebook is optimal.
\end{proposition}

\begin{proof}
Let the plane be $\{x:\langle x,\nu\rangle=h\}$ with $|\nu|=1$. Write $G=(X,Z)$ with
$Z=\langle G,\nu\rangle$ and $X$ the projection onto $\nu^\perp\cong\R^2$, and $c_i=(v_i,h)$. Then
$2\langle G,c_i\rangle-|c_i|^2=2\langle X,v_i\rangle-|v_i|^2+2hZ-h^2$, so
$V(C)=\E\max_i(2\langle X,v_i\rangle-|v_i|^2)-h^2\le L$.
\end{proof}

\begin{lemma}\label{lem:sphere}
Let $c_1,\dots,c_4$ be affinely independent, with circumcentre $o$ and circumradius $R$, and write
$c_i=o+Ru_i$. Then
\[
 V(C)=2R\,W(-o;U)-R^2-|o|^2\le W(-o;U)_+^2-|o|^2,
\]
with equality if and only if $R=W(-o;U)$.
\end{lemma}

\begin{proof}
Since $|c_i|^2=|o|^2+2R\langle o,u_i\rangle+R^2$, we have
$2\langle G,c_i\rangle-|c_i|^2=2\langle G,o\rangle-|o|^2-R^2+2R\langle G-o,u_i\rangle$. Take the maximum
over $i$ and the expectation, using $\E G=0$. The inequality is $2RW-R^2\le W_+^2$ for $R>0$, with
equality only at $R=W$ (and never when $W\le0$).
\end{proof}

\begin{theorem}[shifted support function inequality]\label{thm:field}
For all unit vectors $u_1,\dots,u_4\in\R^3$ (repetitions allowed) and all $y\in\R^3$,
\[
 W(y;U)\le\sqrt{|y|^2+w^2},
\]
and equality holds only if $y=0$ and $U$ is a regular tetrahedron, that is, $\langle u_i,u_j\rangle=-1/3$
for all $i\ne j$.
\end{theorem}

The proof occupies Sections~\ref{sec:tools} to \ref{sec:weak} and is assembled in
Section~\ref{sec:assembly}.

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:field}]
For coplanar $C$, Proposition~\ref{prop:coplanar} gives $V(C)<w^2$. For affinely independent $C$,
Lemma~\ref{lem:sphere} and Theorem~\ref{thm:field} with $y=-o$ give
$V(C)\le W(-o;U)_+^2-|o|^2\le w^2$. Equality forces equality in Theorem~\ref{thm:field}, so $o=0$ and $U$
is regular, and equality in Lemma~\ref{lem:sphere}, so $R=W(0;U)=w$ (Lemma~\ref{lem:wvalue}).
Conversely the centred regular tetrahedron of circumradius $w$ has $V=2w^2-w^2=w^2$.
\end{proof}

\section{Tools}\label{sec:tools}

\subsection{Elementary properties of the shifted support function}

\begin{lemma}\label{lem:basic}
For fixed $U$: (a) $y\mapsto W(y;U)$ is convex and $1$-Lipschitz; (b) $W(y;U)\ge\max_i\langle y,u_i\rangle\ge-|y|$;
(c) $W(Qy;QU)=W(y;U)$ for every orthogonal $Q$.
\end{lemma}

\begin{proof}
$h_U$ is convex and $1$-Lipschitz, and these properties survive averaging. For (b) use
$\E\max\ge\max\E$. Part (c) is the invariance of $G$.
\end{proof}

By (c) we may always take $y=me$ with $m=|y|$ and a fixed unit vector $e$.
By (b), $W\ge-m$, so for $q>0$ the bound $W<\sqrt{m^2+q}$ implies $|W|<\sqrt{m^2+q}$, which we use without comment when squaring.

\subsection{The centred case}

\begin{lemma}\label{lem:wvalue}
If $U=\Delta$ is a regular tetrahedron, then $W(0;\Delta)=w$.
\end{lemma}
This value is also equation (3.11) of \cite{SHL} at $r=-1/3$; we include a short proof.

\begin{proof}
Let $C_i$ be the Voronoi cone $\{v:\langle v,u_i\rangle\ge\langle v,u_j\rangle\ \forall j\}$. For a
polyhedral cone $C$ with apex $0$, the divergence theorem applied to $-\nabla\phi=x\phi$ gives
$\E[G\one_{G\in C}]=-\sum_F\bigl(\int_F\phi\,dS\bigr)n_F$, with $n_F$ the outer normals of the faces. A face
of $C_i$ is a planar sector with apex $0$, and the integral of the standard Gaussian density over a
sector of angle $\theta$ in a plane through $0$ is $\theta/(2\pi)^{3/2}$. The faces of $C_i$ lie in the
bisector planes of $u_i$ and $u_j$ ($j\ne i$), with $\langle-n_F,u_i\rangle=|u_i-u_j|/2=\sqrt{2/3}$, and
each is the sector spanned by two of the rays through $-u_k$, $k\ne i,j$, so its angle is $\alpha$.
Hence $\E[\langle G,u_i\rangle\one_{C_i}]=3\alpha\sqrt{2/3}/(2\pi)^{3/2}$ and, summing over the four cells,
$W(0;\Delta)=12\alpha\sqrt{2/3}/(2\pi)^{3/2}=2\sqrt3\alpha/\pi^{3/2}$.
\end{proof}

\begin{theorem}[Mulgund {\cite[Theorem~1.1]{Mulgund2}}]\label{thm:mulgund}
Let $n\ge2$ and let $(X_1,\dots,X_n)$ be a centred Gaussian vector with unit variances. Then for every real $t$,
$\mathbb P\{\max_iX_i\le t\}\ge\mathbb P\{\max_iS_i\le t\}$, where $S$ is the regular simplex vector
(covariances $-1/(n-1)$), and for each fixed $t>0$ equality holds only if
$\operatorname{Cov}(X_i,X_j)=-1/(n-1)$ for all $i\ne j$.
\end{theorem}

\begin{corollary}\label{cor:zero}
For all unit vectors $U$, $W(0;U)\le w$, with equality only if $U$ is a regular tetrahedron.
\end{corollary}
This is the three-dimensional simplex mean width theorem of Sun, Hu and Lan \cite[Theorems~1.1--1.2]{SHL};
we derive it from Theorem~\ref{thm:mulgund}, whose strict form gives the equality case.

\begin{proof}
$X_i=\langle G,u_i\rangle$ are standard normals with covariances $\langle u_i,u_j\rangle$, and
$h_\Delta(G)$ has the law of $\max_iS_i$ for $n=4$. With $F_U(t)=\mathbb P\{h_U(G)\le t\}$,
$W(0;\Delta)-W(0;U)=\int_\R(F_U-F_\Delta)\,dt\ge0$, and if $U$ is not regular the integrand is strictly
positive on $(0,\infty)$. Conclude with Lemma~\ref{lem:wvalue}.
\end{proof}

We also need the per-radius form. Write $\sigma$ for the normalised area on $S^2$.

The case we need, four caps on $S^2$, is classical: it follows from the moment theorem of Fejes T\'oth
\cite[Theorem~2]{FT48} and appears in \cite[p.~27, (4)]{FT50}, as Jin, Li, Tan and Wang note
\cite[p.~2]{JLTW}. We quote it in the form of their general theorem.

\begin{theorem}[Jin, Li, Tan and Wang {\cite[Theorem~1.1]{JLTW}}; for $D=3$ and $N=4$, Fejes T\'oth \cite{FT48,FT50}]\label{thm:caps}
For $3\le N\le D+1$, congruent spherical caps on $S^{D-1}$ with $N$ centres cover the largest area when
the centres form a regular simplex. In particular, for any four unit vectors $U$ in $\R^3$ and every
$t\in[-1,1]$,
\[
 \sigma\{\omega\in S^2:h_U(\omega)\le t\}\ \ge\ \sigma\{\omega\in S^2:h_\Delta(\omega)\le t\}.
\]
\end{theorem}

\subsection{Soft covering}

For real numbers $q_1,\dots,q_n$ and $\lambda$,
\begin{equation}\label{eq:soft}
 \max_iq_i\le\lambda+\sum_i(q_i-\lambda)_+ ,
\end{equation}
since either the maximum is at most $\lambda$ or the sum contains the term $\max_iq_i-\lambda$.
Applied with $q_i=\langle Y,u_i\rangle$ and a measurable function $\lambda(Y)$ of the Gaussian point
$Y$ with $\E|\lambda(Y)|<\infty$, and averaged, \eqref{eq:soft} bounds $\E\max_i$ by $\E\lambda$ plus
four times the largest value of a \emph{single-vector} quantity, so the supremum over $U$ is taken
outside the Gaussian integral. This is the dual bound of Gou and Long \cite[Lemma~1]{GL}, who use it
with a threshold depending on $|Y|$ to settle three points; our contribution in Sections~\ref{sec:large}
and~\ref{sec:band} is the particular covers, the Poisson reduction of the single-vector terms, and their
rigorous evaluation.

\subsection{A Poisson--gamma identity}

\begin{lemma}\label{lem:poisson}
Let $X\sim N(0,I_2)$, $\xi\in\R^2$ and $T=|X-\xi|^2/2$. Then the law of $T$ is the mixture of
$\mathrm{Gamma}(k+1,1)$ over $k\sim\Poi(|\xi|^2/2)$. For $x>0$ and integers $k\ge0$,
\begin{equation}\label{eq:hk}
 h_k(x):=\E\bigl(x-\mathrm{Gamma}(k+1,1)\bigr)_+=x-k-1+e^{-x}\sum_{j=0}^k(k+1-j)\frac{x^j}{j!}
 =\E\bigl(\Poi(x)-k-1\bigr)_+ ,
\end{equation}
and $0\le h_k(x)\le x$.
\end{lemma}

\begin{proof}
Gaussian integration gives $\E e^{-sT}=(1+s)^{-1}\exp\{-As/(1+s)\}=e^{-A}\sum_k\frac{A^k}{k!}(1+s)^{-k-1}$
with $A=|\xi|^2/2$, which identifies the mixture. In \eqref{eq:hk}, all three expressions vanish at
$x=0$ and have derivative $\mathbb P\{\mathrm{Gamma}(k+1,1)\le x\}=\mathbb P\{\Poi(x)\ge k+1\}$.
\end{proof}

\subsection{A polygon bound for the polar angle}

\begin{lemma}\label{lem:polygon}
Let $\Psi:\R^2\to\R$ be convex and even in its first argument. Let $0=p_0<p_1<\dots<p_N<\infty$ and
$p_{N+1}=\infty$, and put
\[
 v(p,q)=\Bigl(\frac{p+q}{1+pq},\frac{1-pq}{1+pq}\Bigr),\qquad v(p,\infty)=(1/p,-1).
\]
Then $\sup\{\Psi(r,t):r\ge0,\ r^2+t^2=1\}\le\max_{0\le j\le N}\Psi(v(p_j,p_{j+1}))$.
\end{lemma}

\begin{proof}
An even convex function of one variable is nondecreasing on $[0,\infty)$, so $\Psi(r,t)\le\Psi(r',t)$
for $0\le r\le r'$. The tangent to the unit circle at $(2p,1-p^2)/(1+p^2)$ is
$r=L_p(t)=(1+p^2-(1-p^2)t)/(2p)$, and the lower envelope $\min_{1\le j\le N}L_{p_j}$ lies to the right
of the half circle. It is piecewise affine with the vertices $v(p_j,p_{j+1})$ (the slopes
$(p^2-1)/(2p)$ increase with $p$ and the crossing heights $(1-pq)/(1+pq)$ decrease), the first and last
being its intersections with $t=1$ and $t=-1$. Each point of the half circle is therefore to the left of
a point of a segment between consecutive vertices, and convexity bounds $\Psi$ on that segment by the
larger endpoint value.
\end{proof}

\subsection{Convex interpolation in the field strength}

\begin{lemma}\label{lem:interp}
Let $0<a<b$, $q>0$, $T_q(s)=\sqrt{s^2+q}$, and suppose that $W(ae;U)\le F_a$ and $W(be;U)\le F_b$ for
all $U$. If
\[
 F_a+\eta<T_q(a),\qquad F_b+\eta<T_q(b),\qquad \eta\ge\frac{q(b-a)^2}{8(a^2+q)^{3/2}},
\]
then $W(se;U)<T_q(s)$ for all $s\in[a,b]$ and all $U$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:basic}(a), $W(se;U)$ lies below the chord of $F_a,F_b$, which lies below the chord of
$T_q(a)-\eta$ and $T_q(b)-\eta$. Since $T_q''(s)=q/(s^2+q)^{3/2}\le q/(a^2+q)^{3/2}$ on $[a,b]$, the chord of $T_q$
exceeds $T_q$ by at most $q(b-a)^2/(8(a^2+q)^{3/2})\le\eta$.
\end{proof}

\section{The planar constant and the large field}\label{sec:large}

\subsection{A rational lower bound for $w^2$}
With $p_0=3927/1250$ and $a_0=1/3+1/162+1/3240+5/244944$, Machin's formula
$\pi=16\arctan(1/5)-4\arctan(1/239)$ with alternating Taylor bounds gives $\pi<p_0$, and integrating
the positive binomial series of $(1-x^2)^{-1/2}$ through $x^6$ gives $\arcsin(1/3)>a_0$. Since
$\alpha=\pi/2+\arcsin(1/3)$ and $p\mapsto12(p/2+a)^2/p^3$ is decreasing for $a>0$,
\begin{equation}\label{eq:wlow}
 w^2>\frac{12(p_0/2+a_0)^2}{p_0^3}>\frac{883}{625}=1.4128 .
\end{equation}

\subsection{The planar constant}

Let $N\sim\Poi(2a/5+1/2)$ and $M\sim\Poi(a)$ be independent and put
$f(a)=\E(N-M-1)_+$ and $\theta=\sup_{a\ge0}f(a)$.

\begin{theorem}\label{thm:L}
$\theta<159/1000$ and $L\le 3/5+(24/5)\theta<852/625$.
\end{theorem}

\begin{proof}
\emph{Soft cover.} This is the dual bound of \cite[Lemma~1]{GL} with the threshold
$(1-\mu)R^2-\nu$ in their notation; \cite[Section~V]{GL} applies it to four points in the plane and
reports a numerical bound equivalent to $L\lesssim1.2746$ for one threshold. We need a rigorous bound,
and a cruder one suffices. Apply \eqref{eq:soft} with $q_i=2\langle X,v_i\rangle-|v_i|^2$ and
$\lambda=\mu|X|^2+\nu$, $\mu=3/5$, $\nu=-3/5$, so $\E\lambda=2\mu+\nu=3/5$. By rotation the term for
$v_i$ depends on $s=|v_i|$ only. Completing the square,
$q_i-\lambda=2\mu\{b-T\}$ with $T=|X-(s/\mu)e_1|^2/2$, $a=s^2/(2\mu^2)$ and $b=(1-\mu)a+1/2=2a/5+1/2$.
Lemma~\ref{lem:poisson} gives $\E(q_i-\lambda)_+=2\mu f(a)\le\frac65\theta$, and summing over four
vectors gives $L\le3/5+(24/5)\theta$.

\emph{Curvature of $f$.} Write $D=N-M$ and $p_j=\mathbb P\{D=j\}$. Increasing $a$ acts on functions of
$D$ through the generator $(\mathcal Lg)(j)=\frac25(g(j+1)-g(j))+(g(j-1)-g(j))$, so with
$g(j)=(j-1)_+$ we get $f'=\frac25\mathbb P\{D\ge1\}-\mathbb P\{D\ge2\}$ and
$f''=\frac4{25}p_0-\frac45p_1+p_2\ge-\frac45p_1$. Conditioning on $M$, $p_1$ is at most a Poisson
point mass, and $\max_{b,k\ge1}e^{-b}b^k/k!=1/e$. Hence $f''\ge-4/(5e)>-8/27$. On an interval of length
$1/2$, adding $\frac4{27}a^2$ makes $f$ convex, so $f$ exceeds the chord of its endpoint values by at most
$\frac{8}{27}\cdot\frac{1}{2}\cdot\frac{1}{16}=1/108$.

\emph{Table.} For $a=j/2$, $0\le j\le22$, and $b=2a/5+1/2$, put
\[
 S_{40}(a)=\sum_{n=2}^{40}\sum_{r=0}^{n-2}(n-r-1)\frac{b^na^r}{n!\,r!},\qquad
 E_{160}(x)=\sum_{r=0}^{160}\frac{x^r}{r!}.
\]
The part of $f(a)$ with $N\le40$ is $e^{-a-b}S_{40}(a)\le S_{40}(a)/E_{160}(a+b)$, and the rest is at most
$\E[N\one_{N\ge41}]\le 5^{41}/(40!\,(1-5/41))<10^{-18}$. The 23 exact rational comparisons
$S_{40}(a)/E_{160}(a+b)<u_j$ in Table~\ref{tab:kappa} hold, the largest $u_j$ being $0.149727$, so
$f<0.149727+1/108+10^{-18}<0.159$ on $[0,11]$.

\emph{Tail.} For $\vartheta>1$, $v_+\le\vartheta^{v}/(e\log\vartheta)$. With $v=D-1$ and $\vartheta=8/5$,
$f(a)\le\exp(3/10-27a/200)/((8/5)e\log(8/5))$, and with $\log(8/5)>6/13$, $e>27/10$ and
$e^{237/200}>16/5$ this is below $1625/10368<0.159$ for $a\ge11$.
Finally $3/5+(24/5)(159/1000)=852/625$.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrrrrrrrrr}
\toprule
$a$ & $u$ & $a$ & $u$ & $a$ & $u$ & $a$ & $u$ & $a$ & $u$ & $a$ & $u$\\
\midrule
0 & .106531 & 2 & .149403 & 4 & .127985 & 6 & .100672 & 8 & .077032 & 10 & .058265\\
.5 & .132117 & 2.5 & .146042 & 4.5 & .121055 & 6.5 & .094314 & 8.5 & .071893 & 10.5 & .054283\\
1 & .145016 & 3 & .140882 & 5 & .114112 & 7 & .088245 & 9 & .067058 & 11 & .050558\\
1.5 & .149727 & 3.5 & .134700 & 5.5 & .107289 & 7.5 & .082483 & 9.5 & .062519 & &\\
\bottomrule
\end{tabular}
\caption{Rational upper bounds $u$ for $S_{40}(a)/E_{160}(a+b)$, which bound $f(a)$ up to $10^{-18}$.}
\label{tab:kappa}
\end{table}

\subsection{Slicing}

\begin{proposition}\label{prop:slice}
For every $U$, every unit $e$ and $m\ge0$,
\[
 W(me;U)\le\psi_L(m):=\E\sqrt{(m+Z)^2+L},\qquad Z\sim N(0,1).
\]
\end{proposition}

\begin{proof}
Write $G=Ze+X$ with $X$ standard Gaussian in $e^\perp$, $s=m+Z$ and $u_i=t_ie+w_i$. For $|s|>0$ and
$\tau>0$, $st_i\le|s|\sqrt{1-|w_i|^2}\le\frac{|s|}{2\tau}(1-|w_i|^2+\tau^2)$. With
$v_i=(|s|/\tau)w_i$,
\[
 \E_X\max_i\langle se+X,u_i\rangle\le\frac{|s|(1+\tau^2)}{2\tau}+\frac{\tau}{2|s|}\E_X\max_i\bigl(2\langle X,v_i\rangle-|v_i|^2\bigr)
 \le\frac{|s|(1+\tau^2)}{2\tau}+\frac{\tau L}{2|s|}.
\]
The choice $\tau=|s|/\sqrt{s^2+L}$ gives $\sqrt{s^2+L}$; integrate over $Z$.
\end{proof}

\begin{proposition}\label{prop:mono}
For every $L>0$, $h_L(m)=\psi_L(m)^2-m^2$ is strictly decreasing on $m>0$.
\end{proposition}

\begin{proof}
Let $S=m+Z$ and $g(s)=\sqrt{s^2+L}$. Since $gg'=s$, $\frac12h_L'(m)=\E g(S)\E g'(S)-m=-\operatorname{Cov}(g(S),g'(S))$.
Conditioning on $|S|=r$, $\E[g'(S)\mid|S|=r]=\frac{r}{\sqrt{r^2+L}}\tanh(mr)$, since the density ratio at
$\pm r$ is $e^{2mr}$. For $m>0$ this and $\sqrt{r^2+L}$ are strictly increasing in $r$, so the
covariance is strictly positive.
\end{proof}

\begin{theorem}[large field]\label{thm:large}
For $m\ge 11/2$ and all $U$, $W(me;U)^2-m^2<1.41213<883/625$.
\end{theorem}

\begin{proof}
For $A,x>0$, $\sqrt x\le\sqrt A\sum_{j=0}^{13}\binom{1/2}{j}\bigl(\frac{x-A}{A}\bigr)^j$, because the
fourteenth derivative of $\sqrt x$ is negative and the Lagrange remainder carries the even factor
$(x-A)^{14}$. Take $x=(m+Z)^2+L_0$ with $L_0=852/625$ and $A=m^2+L_0+13$. Then
$\psi_{L_0}(m)\le B_{13}(m)=\sqrt A\sum_{j\le13}\binom{1/2}{j}M_j(m)A^{-j}$ with
$M_j(m)=\E(Z^2+2mZ-13)^j$, a polynomial with rational coefficients. One exact rational evaluation gives
$1.41212<B_{13}(11/2)^2-(11/2)^2<1.41213$. By Propositions~\ref{prop:slice} and~\ref{prop:mono},
$W(me;U)^2-m^2\le h_{L_0}(m)\le h_{L_0}(11/2)<1.41213$ for $m\ge11/2$, using $|W|\le\psi_{L_0}$
(Lemma~\ref{lem:basic}(b) and $\psi_{L_0}(m)>m$).
\end{proof}

\section{The intermediate field}\label{sec:band}

Take $e=e_3$ and $Y=(X_1,X_2,m+Z)$ with independent standard normals, so that $W(me_3;U)=\E h_U(Y)$.
For a measurable function $\lambda(Y)$ with $\E|\lambda(Y)|<\infty$ that depends on $|Y'|^2=X_1^2+X_2^2$ and $Y_3$ only, \eqref{eq:soft} and
rotation about $e_3$ give
\begin{equation}\label{eq:nodebound}
 W(me_3;U)\le\E\lambda(Y)+4\sup_{r\ge0,\ r^2+t^2=1}\Psi_m(r,t),\qquad
 \Psi_m(r,t)=\E\bigl(rX_1+tY_3-\lambda(Y)\bigr)_+ .
\end{equation}
$\Psi_m$ extends to a convex function on $\R^2$, even in $r$ (by $X_1\mapsto-X_1$), so
Lemma~\ref{lem:polygon} bounds the supremum by finitely many vertex values. The bound is uniform in $U$
and $e$, and Lemma~\ref{lem:interp} with $q=883/625<w^2$ fills the gaps between nodes.

\subsection{Nodes $0.7\le m\le 5.5$}

Here $\lambda=a|Y'|^2+bY_3^2+cY_3+d$ with rational $a>0$, $0\le b<a$. Completing the transverse square,
$rX_1-a|Y'|^2=2a(A-T)$ with $A=r^2/(8a^2)$ and $T=\frac12|(X_1,X_2)-\frac{r}{2a}e_1|^2$, so by
Lemma~\ref{lem:poisson}
\[
 \Psi_m(r,t)=2ae^{-A}\sum_{k\ge0}\frac{A^k}{k!}\int_{B(y)>0}h_k(B(y))\,\phi(y-m)\,dy,\qquad
 B(y)=A+\frac{(t-c)y-by^2-d}{2a}.
\]
Each integral is a finite closed form: the region $\{B>0\}$ is an interval, $h_k(B)$ is a polynomial in $y$
plus $e^{-B}$ times a polynomial, and $e^{-B(y)}\phi(y-m)$ is a constant multiple of a normal density
with mean $(m-(t-c)/(2a))/(1-b/a)$ and variance $1/(1-b/a)$, so the integral reduces to truncated
normal moments, computed by the recurrence
$J_n=MJ_{n-1}+(n-1)VJ_{n-2}+V\{\ell^{n-1}f(\ell)-h^{n-1}f(h)\}$ from the normal distribution function.
Since $0\le h_k(B)\le B_+$ and $\E B(m+Z)_+\le A+(|t-c|\sqrt{m^2+1}+|d|)/(2a)=:H$, retaining the
terms $k=0,\dots,K$ of the Poisson sum and dropping $k>K$ costs at most
$2aH\,A^{K+1}/((K+1)!(1-A/(K+2)))$, provided $A<K+2$; with $K=220$ every row has $A\le64$ and
$2aH<100$, and the bound is below $10^{-20}$.

The covers are in Table~\ref{tab:covers}. The polygon parameters are
\[
 P_*=(0,.08,.16,.25,.36,.48,.62,.8,1.05,1.4,2,3,5)
\]
divided by $m$, followed by $\infty$ (at $m=0.7$ an
18-entry refinement of $P_*$ is used), so there are 122 vertex values in all. Each was enclosed in
600-digit directed interval arithmetic, with the normal distribution function enclosed by its power
series below 6 and by a backward continued fraction for the Mills ratio above 6. The resulting uniform
bounds $F_m\ge W(me;U)$ are in Table~\ref{tab:covers}.

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrrrr}
\toprule
$m$ & $a$ & $b$ & $c$ & $d$ & $F_m$ & $\sqrt{m^2+q}-F_m$\\
\midrule
0.7 & .154733 & .076489 & .416233 & .305404 & 1.377290 & 0.00213\\
0.85 & .152642 & .053014 & .506908 & .289914 & 1.455139 & 0.00613\\
1 & .153083 & .033785 & .594325 & .267037 & 1.541862 & 0.01146\\
1.4 & .150962 & 0 & .782278 & .200225 & 1.819251 & 0.01727\\
1.9 & .134458 & 0 & .855329 & .170164 & 2.225090 & 0.01607\\
2.5 & .109069 & 0 & .909096 & .138878 & 2.755136 & 0.01304\\
3.25 & .085485 & 0 & .945194 & .108849 & 3.449968 & 0.01057\\
4.25 & .066124 & 0 & .967582 & .084196 & 4.404676 & 0.00841\\
5.5 & .051431 & 0 & .980516 & .065488 & 5.620308 & 0.00666\\
\bottomrule
\end{tabular}
\caption{Quadratic covers $\lambda=a|y'|^2+by_3^2+cy_3+d$ and certified uniform bounds $F_m$ on
$[0.7,5.5]$, with $q=883/625$.}
\label{tab:covers}
\end{table}

Lemma~\ref{lem:interp} is applied on the eight intervals between consecutive nodes with
$\eta=0.0018$, $0.005$, $0.009$, $0.012$, $0.010$, $0.009$, $0.007$ and $0.005$; each condition is an exact rational comparison after
squaring. Hence $W(me;U)<\sqrt{m^2+q}$ on $[0.7,5.5]$.

\subsection{Nodes $0.45\le m\le 0.7$}

On this range we use a cover that is quadratic in $|Y'|$ and piecewise affine in $Y_3$: on each of 1600 rational slabs covering $[m-8,m+8]$,
$\lambda=a_j|Y'|^2+b_jY_3+c_j$ with $a_j\ge0.045$, and $\lambda=0$ outside. The inner expectation over
$(X_1,X_2)$ is again given exactly by Lemma~\ref{lem:poisson}: on a slab, $rX_1+tY_3-\lambda=2a_j(B-T)$
with $B=A+((t-b_j)y-c_j)/(2a_j)$. The slab contributes only where $B>0$; there, retaining the terms
$k=0,\dots,K$ and dropping $k>K$ changes $2a_j\E(B-T)_+$ by at most
$2a_jB\,e^{-A}A^{K+1}/((K+1)!(1-A/(K+2)))$, provided $A<K+2$ (the program asserts this).
The outer integral over $Y_3$ is a midpoint rule on each slab with explicit error. Let
$H(y)=2a_j\E(B(y)-T)_+$. Because every $\mathrm{Gamma}(k+1,1)$ density is at most $1$,
$0\le H\le2a_jB_+$ and $|H'|\le|t-b_j|$. The derivative $H'=(t-b_j)\,\mathbb P\{T<B(y)\}$ is
continuous, and it is Lipschitz with constant $(t-b_j)^2/(2a_j)$, because the density of $T$ is at most
$1$; $H''$ need not exist where $B=0$, since that density is $e^{-A}>0$ at $0^+$. Hence
$g(y)=H(y)\phi(y-m)$ has a Lipschitz derivative whose constant on each cell is at most an explicit $M$,
and for such $g$ the midpoint error on a cell of width $h$ is at most $Mh^3/24$ (Taylor's theorem with
the integral form of the remainder, applied to $g'$).
Outside $|y-m|\le8$, $\E_X(rX_1+ty)_+\le r/\sqrt{2\pi}+|t||y|$ bounds the contribution by
$(r/\sqrt{2\pi}+|t|m)\,2\mathbb P\{Z>8\}+2|t|\phi(8)$. The mean $\E\lambda$ is in closed form. The polygon has
128 vertices with $p_j$ the rational rounding of $\tan(\pi j/256)$, $1\le j\le127$. All quantities were
enclosed with Arb balls at 100 bits. The certified caps are in Table~\ref{tab:band}; Lemma~\ref{lem:interp}
on the six intervals (with $\eta=C_a(b-a)^2/8$ and $C_a=q/(a^2+q)^{3/2}$, losses between $5.2\cdot10^{-5}$ and $2.1\cdot10^{-4}$)
gives $W(me;U)<\sqrt{m^2+q}$ on $[0.45,0.7]$.

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrrrr}
\toprule
$m$ & cap & $\sqrt{m^2+w^2}-\text{cap}$ & & $m$ & cap & $\sqrt{m^2+w^2}-\text{cap}$\\
\midrule
0.45 & 1.2706373841 & 0.00031 & & 0.6 & 1.3240743900 & 0.00740\\
0.475 & 1.2784921049 & 0.00152 & & 0.65 & 1.3450985574 & 0.00964\\
0.5 & 1.2867659204 & 0.00274 & & 0.7 & 1.3676299381 & 0.01180\\
0.55 & 1.3046034842 & 0.00510 & & & &\\
\bottomrule
\end{tabular}
\caption{Certified uniform upper bounds for $W(me;U)$ on $[0.45,0.7]$.}
\label{tab:band}
\end{table}

\begin{theorem}[intermediate field]\label{thm:band}
For $9/20\le m\le11/2$ and all $U$, $W(me;U)<\sqrt{m^2+883/625}$.
\end{theorem}

\section{The weak field}\label{sec:weak}

In this section $R=\E|G|=\sqrt{8/\pi}$, $\kappa=3/R$, $m_*=9/20$ and $x=\kappa m$. Interval
arithmetic gives $\kappa m_*<423/500$, so $0\le x\le 423/500$ throughout.

\begin{theorem}[weak field]\label{thm:weak}
For all four unit vectors $U$, all unit $e$ and $0\le m\le9/20$,
\[
 W(me;U)\le\sqrt{w^2+m^2}-\frac{m^2}{500}.
\]
\end{theorem}

\subsection{The uncovered part of the sphere}

Let $D_4$ have density $\frac12r^3e^{-r^2/2}$ on $r>0$ and put $f_m(v)=e^{-m^2/2}\E e^{mvD_4}$.

\begin{lemma}\label{lem:loss}
With $R_m=\E|G+me|$,
\begin{equation}\label{eq:loss}
 \frac{R_m-W(me;U)}{R}=\int_{-1}^1\int_{S^2}\one\{h_U(\omega)\le t\}\,f_m(\langle e,\omega\rangle)\,d\sigma(\omega)\,dt,
 \qquad R_m\le R\Bigl(1+\frac{m^2}{6}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
The density of $G+me$ is $\phi(x)e^{m\langle e,x\rangle-m^2/2}$. In polar coordinates the radial
law of $|G|$ is $\sqrt{2/\pi}\,r^2e^{-r^2/2}$, and weighting it by $r/R$ gives the law of $D_4$. By
homogeneity of $h_U$, $W(me;U)=R\int h_U(\omega)f_m(\langle e,\omega\rangle)\,d\sigma$ and
$R_m=R\int f_m\,d\sigma$, and $1-h_U(\omega)=\int_{-1}^1\one\{h_U(\omega)\le t\}\,dt$.
For the second claim, $\sqrt a=c_*^{-1}\int_0^\infty(1-e^{-sa})s^{-3/2}ds$ with
$c_*=\int_0^\infty(1-e^{-s})s^{-3/2}ds$, and $\E e^{-s|G+me|^2}=(1+2s)^{-3/2}\exp(-sm^2/(1+2s))$ is convex in
$m^2$; hence $R_m$ is concave in $m^2$. Its derivative in $m^2$ at $0$ is $R/6$, from
$\E D_4^2=4$, $\int\langle e,\omega\rangle^2d\sigma=1/3$ and the factor $e^{-m^2/2}$. A concave function lies
below its tangent.
\end{proof}

Thus the task is a lower bound on the weighted uncovered area. At $m=0$, $f_0\equiv1$ and the bound
is Theorem~\ref{thm:caps} integrated over $t$. For $m>0$ the weight $f_m$ tilts the sphere towards $e$,
and a direct rearrangement loses a first-order term. We remove it by a change of variables.

\subsection{A height-dependent boost}

Choose coordinates with axis $e$ and write $z=\langle e,\omega\rangle$. For $\beta\in\R$ let $B_\beta$ be
the linear map of $\R^3\times\R\ni(\omega,t)$ that fixes the two transverse coordinates and sends
\[
 (z,t)\mapsto(\cosh\beta\,z+\sinh\beta\,t,\ \cosh\beta\,t+\sinh\beta\,z),
\]
and let $\Phi_\beta(\omega,t)=(\omega',t')$ be $B_\beta(\omega,t)$ divided by the length $\rho$ of its
spatial part. $B_\beta$ preserves $|v|^2-t^2$, so $|t'|\le1$ when $|t|\le1$; positive rescaling
commutes with $B_\beta$, so $\Phi_\gamma\Phi_\beta=\Phi_{\gamma+\beta}$. Put
\[
 t_0=\frac13,\quad t_1=\frac1{\sqrt3},\qquad g(t)=\frac{t+2}{3(1+t)^2},\qquad
 u(t)=tg(t)=\frac{1-(1+t)^{-2}}{3},\qquad t_0\le t\le1,
\]
\[
 y=\frac{xg(t)}{2},\quad\beta(t)=2\artanh y,\quad L=1-y^2,\quad C=1+y^2,\quad S=2y,
\]
\begin{equation}\label{eq:HPJ}
 H=Cz+St,\qquad P=L^2(1-t^2)+(Ct+Sz)^2,\qquad J=L+x(4u-1)z.
\end{equation}
Since $g\le7/16$, $0\le y<1/5$. Also $\cosh\beta=C/L$, $\sinh\beta=S/L$, $\rho=\sqrt P/L$ and
$\langle e,\omega'\rangle=H/\sqrt P$.

\begin{lemma}\label{lem:boost}
The map $(\omega,t)\mapsto\Phi_{\beta(t)}(\omega,t)$ is injective on $S^2\times[t_0,1]$ with Jacobian
$L^3J/P^2$ with respect to $d\sigma\,dt$. For each $t$ there are four unit vectors $U_t$ with
$h_U(\omega')\le t'$ if and only if $h_{U_t}(\omega)\le t$. Consequently
\begin{equation}\label{eq:boosted}
 \frac{R_m-W(me;U)}{R}\ge\int_{t_0}^1\int_{\{h_{U_t}\le t\}}F(t,z)\,d\sigma\,dt,\qquad
 F(t,z)=\frac{L^3J}{P^2}\,f_m\!\Bigl(\frac{H}{\sqrt P}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Jacobian.} For fixed $\beta$ the flow $\beta\mapsto\Phi_\beta$ has velocity
$V=(t(1-z^2),\,z(1-t^2))$ in the $(z,t)$ coordinates and leaves the azimuth unchanged; the normalised
area is $dz\,d\varphi/(4\pi)$. The divergence of $V$ is $-4tz$, and along the flow
$d\log\rho/d\beta=z't'$, so the Jacobian of $\Phi_\beta$ is $\rho^{-4}$ (the logarithmic derivative of the
Jacobian of a flow is its divergence). If $\beta$ depends on $t$, the group law adds
$\beta'(t)\,D\Phi_\beta V$ to the image of the height direction, which multiplies the Jacobian by
\[
 1+\beta'(t)z(1-t^2)=\frac JL,\qquad \beta'(t)=\frac{xg'(t)}{L},\quad(1-t^2)g'(t)=4u(t)-1.
\]
This is positive because $L>24/25$ and $7/48\le u\le1/4$.

\emph{Injectivity.} For a fixed output $(\omega',t')$, the possible input heights are the zeros on $[t_0,1]$ of
$t\mapsto\operatorname{height}(\Phi_{-\beta(t)}(\omega',t'))-t$. At each zero the derivative equals
$-1-\beta'(t)z(1-t^2)<0$, with $z$ the latitude of the preimage. A continuous function cannot cross zero
downwards twice in succession, so there is at most one zero, and the height determines the preimage.

\emph{Caps.} With $\langle(v,t),(q,s)\rangle_*=\langle v,q\rangle-ts$, the sign of
$\langle\omega',u_i\rangle-t'$ is the sign of $\langle(\omega,t),B_{-\beta(t)}(u_i,1)\rangle_*$. The null vector
$B_{-\beta(t)}(u_i,1)$ has positive last coordinate $\cosh\beta-\sinh\beta\langle e,u_i\rangle$; dividing by it
gives $(u_{i,t},1)$ with $|u_{i,t}|=1$.

Restrict the integral \eqref{eq:loss} to the image of $S^2\times[t_0,1]$, which discards a nonnegative
part, and change variables.
\end{proof}

\begin{remark}
The rapidity is chosen to remove the first-order term. To first order in $x$, the radial weight
contributes $xz$ (as $\E D_4=\kappa$), the fixed boost contributes $-4xtgz$ through $\rho^{-4}$, and the
moving height contributes $x(1-t^2)g'z$. Since $g$ solves $(1-t^2)g'-4tg+1=0$, these cancel for every $z$
and $t$. A single boost for all heights cannot do this, which is why each cap height gets its own
transformation and its own configuration $U_t$.
\end{remark}

\subsection{The density bound}

Let
\[
 r_-=\frac{282942}{10^6},\quad r_+=\frac{282943}{10^6},\quad\epsilon=\frac1{125},\quad
 A=\frac{r_+}2+\epsilon-u+2u^2,\quad B=1-2r_--3u+4u^2+2g^2.
\]
Both $A$ and $B$ are positive and nonincreasing in $t$: $u$ increases from $7/48$ to $1/4$, $g$ decreases
from $7/16$ to $1/4$, the derivatives of the $u$-parts in $u$ are $4u-1\le0$ and $8u-3<0$, and $A(1)>0$,
$B(1)>0$, $A(t_0)+B(t_0)<0.511$.

\begin{lemma}\label{lem:density}
For $0\le m\le9/20$, $t_0\le t\le1$ and $-1\le z\le1$,
\[
 F(t,z)\ge T_0:=1-x^2(A+Bz^2)>0.
\]
\end{lemma}

\begin{proof}
Positivity of $T_0$ follows from $x<1$ and $A+B\le A(t_0)+B(t_0)<1$.

\emph{Moments.} Integration by parts gives $\E D_4^{n+2}=(n+4)\E D_4^n$, and $\E D_4=\kappa$, so the first
five moments are $\kappa,4,5\kappa,24,35\kappa$. The Taylor polynomial of $e^q$ of degree five is a lower
bound on $\R$ (the remainder has the sign of $q^6$). Taking $q=mD_4H/\sqrt P$ and writing
$v=x^2H^2/P$, $d=\kappa^{-2}\in(r_-,r_+)$,
\[
 \E e^{mD_4H/\sqrt P}\ge1+2dv+d^2v^2+x\frac{H}{\sqrt P}O_d(v),\qquad O_d(v)=1+\frac56dv+\frac7{24}d^2v^2 .
\]
\emph{Signs.} Write $H=H_+-H_-$ with $H_+=C(z+1)\ge0$ and $H_-=C-St\ge0$. For $P>0$,
\[
 l(P)=\frac{4(P+1)}{P^2+6P+1}\le P^{-1/2}\le h(P)=\frac{P^2+6P+1}{4P(P+1)},
\]
both from $P^2+6P+1-4\sqrt P(P+1)=(\sqrt P-1)^4\ge0$. Hence the expectation is at least
\[
 N_0=E(v)+x\{H_+\,l(P)\,O_{r_-}(v)-H_-\,h(P)\,O_{r_+}(v)\},\qquad E(v)=1+2r_-v+r_-^2v^2 .
\]
\emph{Normalisation.} $(e^{m^2/2}-1-m^2/2)/m^4$ is increasing, and its value at $m=9/20$ is below
$13/100$, so $e^{m^2/2}\le E_0:=1+r_+x^2/2+13r_+^2x^4/100$.
It therefore suffices to prove
\begin{equation}\label{eq:seven}
 L^3JN_0\ge P^2E_0T_0,
\end{equation}
since then $N_0>0$ and $F\ge(L^3J/P^2)N_0/E_0\ge T_0$. Inequality \eqref{eq:seven} is proved by the exact
certificate of Section~\ref{sec:cert}.
\end{proof}

\subsection{The polynomial certificate for \eqref{eq:seven}}\label{sec:cert}

The capital letters in this subsection are local names that match the certificate program. Substitute
\[
 x=\frac{X}{Y},\quad t=\frac{T}{V},\quad z=\frac{Z}{W},\qquad
 X=\tfrac{423}{500}i,\ Y=1+i,\ T=1+3j,\ V=3+3j,\ Z=k-1,\ W=k+1,
\]
with $i,j,k\ge0$; this parametrises $[0,423/500)\times[t_0,1)\times[-1,1)$, and the remaining boundary
follows by continuity. Put $D=3(T+V)^2$, $a_1=T+2V$, $A_1=Xa_1V$, $B_1=2YD$ and $K=B_1^2VW$, so that
$g=a_1V/D$, $u=Ta_1/D$, $y=A_1/B_1$. Define the scaled quantities
\[
 \widehat L=(B_1^2-A_1^2)VW,\quad\widehat C=B_1^2+A_1^2,\quad\widehat S=2A_1B_1,\quad
 \widehat J=\widehat L+4\widehat STZ-4XYD^2VZ,
\]
\[
 \widehat H_+=\widehat CV(Z+W),\quad\widehat H_-=(\widehat CV-\widehat ST)W,\quad\widehat H=\widehat H_+-\widehat H_-,
\]
\[
 \widehat P=\widehat L^2+\widehat S^2(T^2W^2+V^2Z^2)+2\widehat C\widehat STVZW,
\]
which equal $L,J,H,H_\pm$ times $K$, $C,S$ times $B_1^2$, and $P$ times $K^2$ (using $C^2-S^2=L^2$). Let
\[
 U_1=\widehat P+K^2,\quad R_1=U_1^2+4\widehat PK^2,\quad F_1=4K\widehat PU_1R_1,\quad h_1=X^2\widehat H^2,\quad y_1=Y^2\widehat P,
\]
so that $v=h_1/y_1$, $l(P)=4K^2U_1/R_1$ and $h(P)=R_1/(4\widehat PU_1)$. With
$\widehat E=y_1^2+2r_-y_1h_1+r_-^2h_1^2$ and $\widehat O_d=y_1^2+\frac56dy_1h_1+\frac7{24}d^2h_1^2$,
\[
 N=Y\widehat EF_1+X\bigl(16\,\widehat O_{r_-}\widehat H_+K^2\widehat PU_1^2-\widehat O_{r_+}\widehat H_-R_1^2\bigr),
\]
and $N_0=N/(Y^5\widehat P^2F_1)$. Finally $E_1=Y^4+r_+X^2Y^2/2+13r_+^2X^4/100$, $D_1=D^2W^2$ and
$T_1=Y^2D_1-X^2\{(D^2A)W^2+(D^2B)Z^2\}$, where $D^2A$ and $D^2B$ are polynomials; then $E_0=E_1/Y^4$ and
$T_0=T_1/(Y^2D_1)$. Multiplying \eqref{eq:seven} by the positive quantity
$K^4Y^6\widehat P^2F_1D_1$ turns it into $\mathcal P\ge0$ for the polynomial
\[
 \mathcal P=Y\widehat L^3\widehat JND_1-E_1T_1\widehat P^4F_1,
\]
which is homogeneous of degree 40 in $(X,Y)$. Expanding $\mathcal P$ as a polynomial in $(i,j,k)$, exactly
over $\mathbb Q$, the coefficients of $i^0$ and $i^1$ vanish identically, and for each $2\le n\le40$ the
coefficient of $i^n$ is a polynomial in $(j,k)$ of bidegree at most $(89,19)$ with all $90\times20=1800$
coefficients strictly positive: 70{,}200 positive rational numbers in all. Hence $\mathcal P\ge0$ for
$i,j,k\ge0$, which proves \eqref{eq:seven}. (The substitution $x=x_{\max}i/(1+i)$ turns positivity of
the coefficients in $i$ into positivity in the Bernstein basis on $[0,x_{\max}]$.)

\subsection{Integration over heights}

Let $p(t)=\sigma\{h_\Delta\le t\}$ for a regular tetrahedron $\Delta$, and $Q(p)=p-p^2+p^3/3$.

\begin{lemma}\label{lem:height}
For every $t\in[t_0,1]$,
$\int_{\{h_{U_t}\le t\}}F(t,z)\,d\sigma\ge p(t)-x^2\bigl(Ap(t)+BQ(p(t))\bigr)$.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:caps} the set has measure at least $p(t)$. By Lemma~\ref{lem:density} we may replace
$F$ by $T_0=1-x^2(A+Bz^2)$, which is positive and nonincreasing in $|z|$, so its integral over a set of
measure at least $p$ is at least its integral over $\{|z|\ge1-p\}$. As $|z|$ is uniform on $[0,1]$,
that integral is $p-x^2(Ap+BQ(p))$, since $\int_{1-p}^1v^2dv=Q(p)$.
\end{proof}

\begin{lemma}\label{lem:p}
$p=0$ on $[-1,t_0]$, $p(t)=2t-1$ on $[t_1,1]$, and $p$ is convex on $[t_0,t_1]$. Moreover
$\int_{t_0}^1p\,dt=1-w/R$ and $\int_{t_0}^{t_1}p\,dt=\mu:=1-w/R-t_1(1-t_1)$.
\end{lemma}

\begin{proof}
The regular tetrahedron inscribed in the unit sphere contains the ball of radius $1/3$ (its face planes
are $\langle u_i,v\rangle=-1/3$), so $h_\Delta\ge1/3$ on $S^2$. For $t\ge t_1$ the caps
$\{\langle\omega,u_i\rangle>t\}$ are disjoint, as their angular radius is at most half the angle
$\arccos(-1/3)$ between the centres; each has area $(1-t)/2$, so $p=2t-1$. For convexity, split the
sphere by the maximising vertex. On the part belonging to $u_i$, write $\omega=vu_i+\sqrt{1-v^2}\,\xi$
with $\xi$ on the unit circle orthogonal to $u_i$; the constraints are
$\langle u_j,\xi\rangle\le(1-\langle u_i,u_j\rangle)v/\sqrt{1-v^2}$, so the allowed fraction of the circle is
nondecreasing in $v$. By Archimedes, the contribution of this part to $p(t)$ is
$\frac12\int_{-1}^t(\text{fraction})\,dv$, which is convex in $t$. Finally \eqref{eq:loss} with $m=0$ and
$U=\Delta$ gives $\int_{-1}^1p\,dt=1-w/R$ by Lemma~\ref{lem:wvalue}, and $\int_{t_1}^1(2t-1)\,dt=t_1(1-t_1)$.
\end{proof}

\begin{lemma}\label{lem:cost}
With $\mathcal B=\dfrac1{R(w+\sqrt{w^2+m_*^2})}-\dfrac16$,
\[
 \kappa^2\int_{t_0}^1\bigl(Ap+BQ(p)\bigr)dt\le\mathcal C<\mathcal B-\frac1{500R},
\]
where
\[
 \mathcal C=\kappa^2\Bigl[\frac{2\mu}{(t_1-t_0)^2}\int_{t_0}^{t_1}(t-t_0)(A+B)\,dt+\int_{t_1}^1\bigl((2t-1)A+Q(2t-1)B\bigr)dt\Bigr].
\]
\end{lemma}

\begin{proof}
On $[t_0,t_1]$, $Q(p)\le p$, so the integrand is at most $(A+B)p$. Write
$(A+B)p=(A+B)\cdot\frac{p}{t-t_0}\cdot(t-t_0)$. Under the probability measure
$2(t-t_0)\,dt/(t_1-t_0)^2$, $A+B$ is nonincreasing and $p/(t-t_0)$ is nondecreasing (convexity and
$p(t_0)=0$), so by Chebyshev's inequality the mean of the product is at most the product of the means.
This gives the first term; on $[t_1,1]$ we use the exact $p$. The substitution $v=1+t$ gives
$v^2g=(v+1)/3$ and $v^2u=(v^2-1)/3$, so every integrand times $v^4$ is a rational polynomial in $v$ and
$\mathcal C$ is an explicit combination of powers of $v$ and $\log v$ at the endpoints. Arb at 160 bits gives
\[
 \mu=0.0111257528\ldots,\quad\mathcal C=0.0867285232\ldots,\quad\mathcal B=0.0881163079\ldots,
\]
\[
 R(\mathcal B-\mathcal C)=0.0022145840\ldots>\frac1{500}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weak}]
Combine \eqref{eq:boosted}, Lemmas~\ref{lem:height}, \ref{lem:p} and~\ref{lem:cost} and $x=\kappa m$:
\[
 R_m-W(me;U)\ge R\Bigl(1-\frac wR\Bigr)-R\,\mathcal C\,m^2=R-w-R\,\mathcal C\,m^2 .
\]
With $R_m\le R(1+m^2/6)$ from \eqref{eq:loss},
\[
 W(me;U)\le w+R\Bigl(\frac16+\mathcal C\Bigr)m^2\le w+\frac{m^2}{w+\sqrt{w^2+m_*^2}}-\frac{m^2}{500}
 \le\sqrt{w^2+m^2}-\frac{m^2}{500},
\]
the last step because $m^2/(w+\sqrt{w^2+m^2})=\sqrt{w^2+m^2}-w$ and $m\le m_*$.
\end{proof}

\section{Proof of Theorem~\ref{thm:field}}\label{sec:assembly}

Let $y=me$ with $m=|y|$. If $m=0$, Corollary~\ref{cor:zero} gives $W(0;U)\le w$ with equality only at the
regular tetrahedron. If $0<m\le9/20$, Theorem~\ref{thm:weak} gives $W\le\sqrt{w^2+m^2}-m^2/500$. If
$9/20\le m\le11/2$, Theorem~\ref{thm:band} and \eqref{eq:wlow} give $W<\sqrt{m^2+883/625}<\sqrt{m^2+w^2}$.
If $m\ge11/2$, Theorem~\ref{thm:large} gives $W^2<m^2+1.41213<m^2+w^2$ when $W\ge0$. In every case with
$m>0$ the inequality is strict. \qed

\section{Computations and checks}\label{sec:checks}

Every computation in the proof is exact rational arithmetic or interval arithmetic; no step uses
sampling or numerical optimisation. The programs are in the accompanying repository; each check listed
there exits with a nonzero status if it fails. Two kinds of decision in them are not made on enclosures, and
both are covered. Where a program chooses between formulas that are each valid (which tail of the normal
distribution to subtract, power series or continued fraction), any choice gives a valid enclosure. In
the upper band the region $\{B>0\}$ is chosen from the sign of a discriminant or of the linear
coefficient, read at a lower endpoint; a separate program checks that each of these 122 intervals
excludes $0$, and that every argument of the normal distribution function lies in the domain of the
formula used for it. The software was Python~3.14 with mpmath~1.3.0 and python-flint~0.9.0.
\begin{itemize}
\item Theorem~\ref{thm:L} and Theorem~\ref{thm:large}: 23 rational table rows, one rational evaluation
 of $B_{13}(11/2)$ and the rational bounds \eqref{eq:wlow}, in exact arithmetic.
\item Section~\ref{sec:band}, $[0.7,5.5]$: 122 vertex values in 600-digit interval arithmetic and eight
 rational interpolation checks. The normal tail above $6$ uses the Mills ratio
 $R(x)=e^{x^2/2}\int_x^\infty e^{-u^2/2}du=I_0(x)$, where $I_n(x)=\int_0^\infty s^ne^{-xs-s^2/2}ds$.
 Integration by parts gives $xI_0+I_1=1$ and $xI_n+I_{n+1}=nI_{n-1}$ for $n\ge1$, so $\rho_n=I_n/I_{n-1}$ satisfies
 $R=1/(x+\rho_1)$ and $\rho_n=n/(x+\rho_{n+1})$, with $0<\rho_n<n/x$. Starting from the interval
 $[0,N/x]\ni\rho_N$ with $N=2500$ and applying the decreasing maps $r\mapsto n/(x+r)$ encloses $R(x)$.
\item Section~\ref{sec:band}, $[0.45,0.7]$: 896 vertex values with Arb balls at 100 bits and six
 interpolation checks.
\item Theorem~\ref{thm:weak}: the expansion of $\mathcal P$ over $\mathbb Q$ with FLINT (70{,}200
 coefficients, under two CPU seconds) and the constants of Lemma~\ref{lem:cost} in 160-bit Arb.
\end{itemize}

The certificates were also checked by programs that share no evaluation code with them. These checks
are evidence, not part of the proof. The 122 vertex values for $[0.7,5.5]$ were recomputed in floating
point; the largest discrepancy is $5.1\cdot10^{-12}$. A second chain for $[0.7,5.5]$ with a different
cover (axial quadratic), a different treatment of the polar angle (Lipschitz branch and bound) and 15
nodes gives margins $0.0029$ to $0.0080$; it uses Arb balls but converts some endpoints to
nearest-rounded floating point with a fixed allowance of $10^{-10}$, so it is not a second certificate.
The 896 vertex values for $[0.45,0.7]$ were recomputed with a radial Bessel inner integral and
Gauss--Legendre quadrature; every one lies below its certified cap, and the smallest gap at each node is
between $4.38\cdot10^{-6}$ and $6.50\cdot10^{-6}$.
For Theorem~\ref{thm:weak}, a floating-point check with its own finite-difference Jacobian and radial
quadrature gives $\min(F-T_0)/x^2=+0.0037$ on a $6\times23\times31$ grid, and
$\min\bigl(\sqrt{w^2+m^2}-m^2/500-W\bigr)/m^2=+0.083$ over regular tetrahedra, three-fold symmetric
configurations about $e$ and random configurations.

An earlier route to the weak field used a reduction to stable fixed points of Lloyd's algorithm and a
five-dimensional interval cover; Theorem~\ref{thm:weak} supersedes it, and nothing here depends on it.

\section{AI declaration}\label{sec:ai}

This paper and its proofs were produced with AI systems, and the author does not claim to have checked
the mathematics independently. The lead system was Claude Opus 5.5 (Anthropic), which wrote the reduction of Section~\ref{sec:reduction} (including the planar argument for coplanar
codebooks), checked every step of the other systems' arguments by re-deriving them and by independent
code, and wrote the paper. Codex (OpenAI; gpt-6.3-astra) originated the weak-field theorem of
Section~\ref{sec:weak} and its certificate, the table proof of $\theta<159/1000$, the monotonicity of
$h_L$ and the large-field evaluation of Section~\ref{sec:large}, the polygon lemma, and both
intermediate-field certificates of Section~\ref{sec:band}. Claude Fable 5.2 (Anthropic) originated the
slicing bound (Proposition~\ref{prop:slice}), the particular planar cover ($\mu=3/5$, $\nu=-3/5$) with its Poisson form (the bound it is used in is
Gou and Long's \cite[Lemma~1]{GL}), and the convex
interpolation lemma. The results of Mulgund and of Jin, Li, Tan and Wang are used as published; their
authors report Lean formalisations of them. No part of the present paper has been formalised. The author takes responsibility for the content of the
submission.

\end{document}